\documentclass[12pt, notitlepage]{amsart}
\usepackage{latexsym, amsfonts, amsmath, amssymb, amsthm, cite}
\usepackage{enumerate}

\newtheorem{lemma}{Lemma}

\newtheorem{theorem}{Theorem}

\usepackage{graphicx}
\usepackage{mathrsfs}

\title{Hilbert-type inequality with primes}

\author{Kannan Soundararajan}

\address{Department of Mathematics, Stanford University, Stanford, CA, USA}
 \email{ksound@stanford.edu}

\thanks{The  author was partially supported by NSF grant DMS-2100933.}

\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\begin{document}
\maketitle
\vspace{-1.2em}

\begin{abstract}
Let $P$ be a finite set of primes, and let $K_P$ be the matrix whose
off-diagonal entries are $|p-q|^{-1}$ and whose diagonal entries vanish.
It is shown that the operator norm of $K_P$ on $\ell^2(P)$ is bounded by an
absolute constant, uniformly in $P$. 
\end{abstract}

\section{Introduction}
\label{sec:statement}

Answering Problem 22 in Montgomery's list \cite{Montgomery}, this note establishes the following Theorem. 

\begin{theorem}
\label{thm:main}   Let $P$ be a finite set of primes.   Define an operator $K_P$ on the Hilbert space $\ell^2(P)$  by setting 
\begin{equation*}
  (K_P a)(p)=\sum_{\substack{q\in P\\q\ne p}}\frac{a(q)}{|p-q|}.
  \label{eq:kernel}
\end{equation*}
Then there is an absolute constant $C$ such that $\norm{K_P} \le C$.    In other words, if $a(p)$ (for $p\in P$) are arbitrary complex numbers then    
\begin{equation}
  \Big|{\sum_{\substack{p,q\in P\\p\ne q}}
       \frac{a(p)\overline{a(q)}}{|p-q|}}\Big|
  \le
  \sum_{\substack{p,q\in P\\p\ne q}}
       \frac{|a(p)|\,|a(q)|}{|p-q|}
  \le C\sum_{p\in P}|a(p)|^2.
  \label{eq:main-form}
\end{equation}
\end{theorem}

The proof given here is a rewriting of an argument supplied by ChatGPT 6.   My initial interest had been Problem 21 in Montgomery's list, which asked for the optimal constant in a weighted version of Hilbert's inequality.  This was a well-known open problem, with a guessed optimal constant of $\pi$.    The LLM drew my attention to a very recent preprint of Brad Rodgers \cite{Rodgers}, which established that in fact the optimal answer cannot be $\pi$ and must be a little larger (although its true value is not yet determined).   On a whim, I then prompted the LLM to consider Problem 22, and it quickly produced the solution explained here.

 For each integer $j\ge 0$, set $L_j = 2^{2^j}$, and define the operator $T_j$ on $\ell^2(P)$ by setting 
 \begin{equation*} 
 \label{1.3} 
 (T_j a)(p) = \sum_{\substack{ q\in P \\ L_j \le |p-q| < L_{j+1}}} \frac{a(q)}{|p-q|}. 
 \end{equation*} 
 Note that only finitely many of the $T_j$ are non-zero, and that we may write 
 \begin{equation*} 
 \label{1.4} 
 K_P = E + \sum_{j=0}^{\infty} T_j, 
 \end{equation*} 
 where the ``error'' $E$ accounts for the possibility that $2$ and $3$ both belong to $P$.   Explicitly $E=0$ unless $2$ and $3$ are both in $P$, in which case $E$ sends $a(2)$ to $a(3)$ and vice versa, and sends all other $a(p)$ to $0$.  
 
 Since $E$ has operator norm $\le 1$, to establish the boundedness of $K_P$ it is enough to show the boundedness of $\sum_{j=0}^{\infty} T_j$.   Using Schur's inequality (see Lemma \ref{lem:schur}) together with the Brun-Titchmarsh inequality for the number of primes in an interval, one can show that $\norm{T_j} \le A$ for an absolute constant $A$ and all $j$.  Further, by applying Schur's inequality with an upper bound sieve for counting pairs of primes $n$, $n+h$ with $n$ lying in an interval, one can establish that $\norm{T_jT_k} \le B 2^{-|j-k|/2}$ for an absolute constant $B$.   This estimate implies that the operators $T_j$ and $T_k$ are nearly orthogonal when $j$ and $k$ are not close.   The Cotlar-Stein Lemma (see Lemma \ref{lem:cotlar} below) gives a bound for the operator norm of a sum of nearly orthogonal operators, and enables one to deduce the boundedness of $K_P$.   
 
The immediate upper bound for $\norm{K_P}$ is $\ll \log \log (3+ |P|)$.    In his notes to Problem 22, Montgomery mentions a construction of Ruzsa which indicates that the Brun-Titchmarsh bound alone is insufficient to go beyond this first bound.   The new ingredient used in the proof here is a sieve bound for pairs of primes (see \eqref{eq:two-prime}) combined with the Cotlar-Stein Lemma.   Indeed the proof would apply to any set of integers satisfying the sieve bounds recorded in Lemma \ref{lem:sieve}.

 Once $K_P$ is shown to be bounded, the inequality \eqref{eq:main-form} follows by Cauchy-Schwarz:  setting $b(p) = |a(p)|$ we have 
 $$ 
 |\langle a, K_Pa \rangle | \le \langle b, K_P b\rangle \le \norm{b} \norm{K_P b} \le \norm{K_P} \norm{b}^2 = \norm{K_P} \norm{a}^2. 
 $$ 
 
\section{Preliminary Lemmas}
\label{sec:sieve-input}

This section collects together three lemmas used in our proof.  The first lemma records a simple bound for the operator norm of a matrix in terms of its absolute row and column sums.  

\begin{lemma}[Schur's inequality]
\label{lem:schur}  Let $M=(m_{uv})$ be a finite rectangular complex matrix.  Suppose 
\[
 \max_u\sum_v|m_{uv}|\le R,
 \qquad
 \max_v\sum_u|m_{uv}|\le C,
\]
so that the absolute row sums are bounded by $R$, and the absolute column sums by $C$.   Then, the norm of $M$ as an operator from $\ell^2$ to $\ell^2$ satisfies 
\begin{equation*}
 \norm{M} \le\sqrt{RC}.
 \label{eq:schur}
\end{equation*}
\end{lemma}
\begin{proof} 
For every vector $x$, Cauchy--Schwarz gives
\[
 |(Mx)_u|^2 = \Big| \sum_{v} m_{uv} x_v \Big|^2 
 \le\Big(\sum_v|m_{uv}|\Big)
       \Big(\sum_v|m_{uv}|\,|x_v|^2\Big)
 \le R \sum_v|m_{uv}|\,|x_v|^2.
\]
Summing over $u$ and using the column bound yields
$$
 \norm{Mx}^2
 \le R \sum_v|x_v|^2\sum_u|m_{uv}|
 \le RC\norm{x}^2.
 $$
\end{proof}

Our next lemma is the key Cotlar-Stein estimate for the norm of nearly orthogonal operators (see Chapter VII \S 2 of \cite{S}).  

\begin{lemma}[Cotlar--Stein]
\label{lem:cotlar}
For $1\le j\le N$, let  $S_j:\mathcal H\to\mathcal K$ be bounded linear operators between two
complex Hilbert spaces. Put
\begin{equation*}
 A=\max_{j}\sum_{k}\Vert{S_j^*S_k}\Vert^{\frac 12},
 \qquad
 B=\max_{j}\sum_{k}\norm{S_jS_k^*}^{\frac 12}.
 \label{eq:cotlar-hypotheses}
\end{equation*}
Then
\begin{equation*}
 \Big \Vert \sum_{j=1}^NS_j  \Big \Vert \le\sqrt{AB}.
 \label{eq:cotlar-conclusion}
\end{equation*}
\end{lemma}
\begin{proof}  
Write $S=\sum_{j}S_j$, and note that for any integer $m\ge 1$ 
\begin{equation}
 \norm{S}^{2m} = \Vert (S^*S)^{m} \Vert 
 \le\sum_{i_1,\ldots,i_{2m} =1}^N 
 \norm{S_{i_1}^*S_{i_2}S_{i_3}^*S_{i_4}\cdots
              S_{i_{2m-1}}^*S_{i_{2m}}}, 
 \label{eq:cotlar-expansion}
\end{equation}
upon expanding out the power and using the triangle inequality.  Observe that by sub-multiplicativity 
$$ 
\norm{S_{i_1}^*S_{i_2}S_{i_3}^*S_{i_4}\cdots
              S_{i_{2m-1}}^*S_{i_{2m}}} = \norm{\prod_{r=1}^{m} S_{i_{2r-1}}^*S_{i_{2r}}} \le \prod_{r=1}^{m} \norm{S_{i_{2r-1}}^* S_{i_{2r}}}.
 $$ 
On the other hand, by pairing terms differently, we also have 
$$ 
\norm{S_{i_1}^*S_{i_2}S_{i_3}^*S_{i_4}\cdots
              S_{i_{2m-1}}^*S_{i_{2m}}} = \norm{S_{i_1}^*\Big(\prod_{r=1}^{m-1} S_{i_{2r}}S_{i_{2r+1}}^*\Big)S_{i_{2m}}} 
              \le B^2  \prod_{r=1}^{m-1} \norm{S_{i_{2r}} S_{i_{2r+1}}^*},  
 $$
where we used that $\Vert{S_{i_1}^*}\Vert = \Vert{S_{i_1}S_{i_1}^*}\Vert^{\frac 12} \le B$ and similarly $\Vert{S_{i_{2m}}}\Vert = \Vert{S_{i_{2m}}S_{i_{2m}}^*}\Vert^{\frac 12} 
\le B$.     Using the geometric mean of both bounds, we conclude that 
\begin{equation} 
\label{eq:cotlar-chain} 
\norm{S_{i_1}^*S_{i_2}S_{i_3}^*S_{i_4}\cdots
              S_{i_{2m-1}}^*S_{i_{2m}}} \le B \Big( \prod_{r=1}^{m}  \norm{S_{i_{2r-1}}^* S_{i_{2r}}}^{\frac 12}\Big) \Big( \prod_{r=1}^{m-1}  \norm{S_{i_{2r}} S_{i_{2r+1}}^*}^{\frac 12} \Big). 
\end{equation}

Substitute \eqref{eq:cotlar-chain} into \eqref{eq:cotlar-expansion} and
sum first over $i_{2m}$.  This index features only in one term in the products in \eqref{eq:cotlar-chain}, namely $\Vert S_{i_{2m-1}}^* S_{i_{2m}} \Vert^{\frac 12}$, so that we may sum over all choices for $i_{2m}$ and bound that contribution by the maximum row sum $A$.  Sum now over $i_{2m-1}$, which features now only in the product $\Vert S_{i_{2m-2}}S_{i_{2m-1}}^*\Vert^{\frac 12}$ so that this sum may be bounded by $B$.  Proceed in this manner, summing in order over the indices $i_{2m-2}$, $\ldots$, $i_2$, obtaining $m$ factors of $A$ and $m-1$ factors of $B$.   We thus obtain 
$$ 
\Vert S\Vert^{2m} \le B A^m B^{m-1} \sum_{i_1=1}^{N} 1 = A^m B^{m} N. 
$$ 
Taking $2m$-th roots on both sides, and letting $m\to \infty$, the lemma follows.  
 \end{proof}

Finally our third lemma records classical sieve estimates for primes and pairs of primes in intervals.   

\begin{lemma} 
\label{lem:sieve}
There are absolute constants $c_1,c_2$ such that, for every real interval
$I$ of length $R\ge2$,
\begin{equation}
 \# \{ n \in I: \ \ n\text{ prime } \} \le c_1\frac{R}{\log R}.
 \label{eq:one-prime}
\end{equation}
Moreover, for every positive integer $h$,
\begin{equation}
 \#\{n\in I:  n   ,n+h \text { both prime } \}
 \le c_2\frac{h}{\phi(h)}\frac{R}{(\log R)^2}.
 \label{eq:two-prime}
\end{equation}
\end{lemma}
\begin{proof}  The bound \eqref{eq:one-prime} follows from the Brun-Titchmarsh inequality, see Corollary 3.4 of \cite{MV}.   The bound \eqref{eq:two-prime} also follows from a straightforward application of the Selberg sieve.  It may be found as Corollary 3.14 of \cite{MV}, where the right side is given as 
$$ 
\frac{8c(h)R}{(\log R)^2} \Big( 1+ O\Big(\frac{\log \log R}{\log R}\Big)\Big),
$$ 
uniformly in $h$, where $c(h) = c \prod_{p|h, p>2} \frac{p-1}{p-2}$ with $c= 2 \prod_{p>2} (1-1/(p-1)^2)$ being the twin-prime constant.   In Corollary 3.14 it is assumed that $h$ is even and $R\ge 4$, but these are plainly unimportant, and the stated version follows immediately. 
\end{proof}

\section{Proof of the main theorem}
\label{sec:main-proof}

All operators in this section act on
$\ell^2(P)$, and $\one$ denotes the all-ones vector.  We begin by showing that the operator norms of $T_j$ are bounded (uniformly for all $j$).

\begin{lemma}
\label{lem:block-row}
There is an absolute constant $A_0\ge1$ such that for all $j\ge 0$ we have 
$T_j\one\le A_0\one$, and therefore  $\norm{T_j}\le A_0$.
\end{lemma}

\begin{proof} If $p \in P$, then by definition 
$$ 
(T_j\one)(p) = \sum_{\substack{ q\in P \\ L_j \le |p-q| < L_{j+1}}} \frac{1}{|p-q|} \le \sum_{m=2^{j}}^{2^{j+1}-1} \frac{1}{2^m} \sum_{\substack{ q\in P \\ 
2^m \le |p-q| <2^{m+1}}} 1,  
$$
upon splitting the interval $[L_j,L_{j+1})$ into dyadic blocks.   Using the Brun-Titchmarsh inequality \eqref{eq:one-prime}, the above is 
$$ 
\ll \sum_{m=2^{j}}^{2^{j+1}-1} \frac{1}{2^m} \frac{2^m}{m} \ll 1. 
$$ 
This bound shows that the row sums of the matrix defining $T_j$ (in the obvious basis for $\ell^2(P)$) are bounded.  Since the operator is symmetric, the same holds for the column sums.   Therefore, by Schur's inequality (Lemma \ref{lem:schur}) we conclude that $\norm{T_j}\ll 1$.  
\end{proof}

The next lemma is the key step and bounds the operator norm of $T_jT_k$, showing that this norm tends rapidly to zero as $|j-k|$ increases.   

\begin{lemma}
\label{lem:mixed-row}
There is an absolute constant $B_0$ such that, for $0\le j<k$,
\begin{equation}
 T_kT_j\one\le B_0\,2^{j-k}\one.
 \label{eq:mixed-row}
\end{equation}
As a consequence, there exists an absolute constant $D$ such that for all $j$, $k \ge 0$, 
$$
\norm{T_kT_j} \le D 2^{-|j-k|/2}.  
$$ 
\end{lemma}

\begin{proof} We begin with the proof of \eqref{eq:mixed-row}.   Suppose $0\le j < k$ and let $p$ be an element of $P$, and consider $(T_kT_j \one)(p)$.   
Expanding out the definition, this is 
\begin{equation*}
 (T_kT_j\one)(p)
 =\sum_{\substack{r\in P\\L_k\le |p-r|<L_{k+1}}}
       \frac1{|p-r|}
   \sum_{\substack{s\in P\\L_j\le |r-s|<L_{j+1}}}
       \frac1{|r-s|}.
 \label{eq:mixed-expanded}
\end{equation*}
Write $h=|r-s|$ so that $s=r+h$ or $r-h$, and rewrite the above as 
$$ 
\sum_{L_j \le h < L_{j+1}} \frac 1h \Big( \sum_{\substack{ r, r+h \in P \\ L_k \le |p-r|  < L_{k+1}}} \frac{1}{|p-r|} + \sum_{\substack{r, r-h \in  P \\ L_k \le |p-r| <L_{k+1}} } \frac{1}{|p-r|} \Big). 
$$ 
Divide the range $[L_{k},L_{k+1})$ for $|p-r|$ into dyadic blocks $2^m \le |p-r| < 2^{m+1}$ with $2^k \le m < 2^{k+1}$, and use \eqref{eq:two-prime} from Lemma \ref{lem:sieve}.  For the pair $r$, $r+h$ being prime apply \eqref{eq:two-prime} to each of the two intervals for $r$ defined by $2^m \le |p-r| < 2^{m+1}$.  
For the pair $r$, $r-h$ put $n=r-h$ and apply \eqref{eq:two-prime} to each of the corresponding intervals for $n$ translated appropriately.    It follows that 
$$ 
 (T_kT_j\one)(p) \ll \sum_{L_j \le h < L_{j+1}} \frac 1h \sum_{2^k \le m < 2^{k+1}} \frac{1}{2^m}  \frac{h}{\phi(h)}  \frac{2^m}{m^2} \ll \sum_{L_j \le h < L_{j+1}} \frac{1}{\phi(h)} \frac{1}{2^k}. 
 $$
 An elementary argument gives (for all $x\ge 2$) 
 $$ 
 \sum_{h \le x} \frac{1}{\phi(h)} = \sum_{h\le x}\frac 1h \sum_{d|h} \frac{\mu(d)^2}{\phi(d)} 
 = \sum_{d\le x} \frac{\mu(d)^2}{d\phi(d)} \sum_{m\le x/d} \frac 1m \le (1 +\log x) \sum_{d} \frac{\mu(d)^2}{d\phi(d)}  \ll \log x, 
 $$ 
 so that 
 $$ 
 \sum_{L_j \le h < L_{j+1}} \frac{1}{\phi(h)} \ll \log L_{j+1} \ll 2^j.
 $$
 This establishes \eqref{eq:mixed-row}.
 
 Now suppose that $j< k$ and put $M= T_kT_j$.  In the usual basis for $\ell^2(P)$, this matrix has non-negative entries, and the bound \eqref{eq:mixed-row} just established shows that its row sums are bounded by $B_0 2^{j-k}$ for a suitable constant $B_0$.   The column sums of $M$ are the row sums of its transpose $M^{\mathsf T}=T_jT_k$. By Lemma~\ref{lem:block-row} and entrywise
nonnegativity,
\begin{equation*}
 T_jT_k\one\le A_0T_j\one\le A_0^2\one.
 \label{eq:reverse-row}
\end{equation*}
Therefore by Schur's inequality (Lemma \ref{lem:schur}),  we obtain 
\begin{equation*}
 \norm{T_kT_j}
 \le\sqrt{\bigl(B_0 2^{j-k}\bigr)A_0^2}
 = A_0\sqrt{B_0}\,2^{-(k-j)/2}.
 \label{eq:mixed-norm}
\end{equation*}
This establishes the desired bound on $\norm{T_kT_j}$ when $j<k$.   Since the operators $T_j$ are self-adjoint, taking adjoints handles the opposite case $j>k$:  $\norm{T_kT_j} = \norm{(T_kT_j)^*} = \norm{T_j^*T_k^*}  = \norm{T_jT_k}$.  Finally the case $j=k$ is already covered by Lemma \ref{lem:block-row}.  This completes our proof, and moreover a permissible value for $D$ is $\max( A_0^2, A_0 \sqrt{B_0})$.  
  \end{proof}

The proof of our main theorem is now at hand.  Since the operators $T_j$ are self-adjoint, and only finitely many of them are non-zero, we may apply the Cotlar-Stein Lemma together with the bound of Lemma \ref{lem:mixed-row}.  It follows that 
$$ 
\max_j \sum_{k} \norm{T_j^* T_k}^{\frac 12} \le \max_j \sum_k \sqrt{D} 2^{-|j-k|/4}  \le 2\sqrt{D} \sum_{\ell= 0}^{\infty} 2^{-\ell/4} \le 20 \sqrt{D}, 
$$ 
and the same bound applies to $\max_j \sum_k \norm{T_j T_k^*}^{\frac 12}$.   We conclude that 
$$
\norm{K_P} \le \norm{E} + \Big \Vert \sum_{j} T_j \Big\Vert \le 1+ 20\sqrt{D}, 
$$ 
so that $\norm{K_P}$ is uniformly bounded by an absolute constant, as desired.

\end{document}